\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,left=1.95cm,right=1.95cm,top=1.95cm,bottom=2cm]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks,linkcolor=black,citecolor=blue!48!black,urlcolor=blue!48!black]{hyperref}
\newcommand{\paperauthor}{Jared Duker Lichtman}
\author{\paperauthor}
\hypersetup{pdfauthor={\paperauthor},pdftitle={A short proof of the twin prime and Goldbach conjectures over finite fields},pdfsubject={Six-page reconstruction from classical inputs}}
\newcommand{\F}{\mathbb F}
\newcommand{\A}{\mathbb A}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\M}{\mathcal M}
\newcommand{\Lcal}{\mathcal L}
\newcommand{\Sfr}{\mathfrak S}

\newcommand{\K}{\mathbb Q_2}\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\Fr}{\operatorname{Fr}}
\newcommand{\rad}{\operatorname{rad}}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}%
  {-2.2ex plus -.4ex minus -.2ex}{1.1ex plus .2ex}{\normalfont\Large\bfseries}}
\makeatother
\newtheorem{thm}{Theorem}
\newtheorem{prop}{Proposition}
\newtheorem{lemma}{Lemma}
\newcommand{\PP}{\mathbb P}

\begin{document}
\setlength{\jot}{2pt}
\setlength{\abovedisplayskip}{4pt plus 1pt minus 1pt}
\setlength{\belowdisplayskip}{4pt plus 1pt minus 1pt}
\setlength{\abovedisplayshortskip}{3pt}
\setlength{\belowdisplayshortskip}{4pt}

\begin{center}
{\LARGE\bfseries A short proof of the twin prime and Goldbach\\[2pt]
conjectures over $\F_q[T]$}\par
\smallskip{\large\paperauthor\par}
\end{center}
\noindent
Let $\M_n$ denote the monic polynomials of degree $n$ in $\F_q[T]$ and $\mu$ the polynomial M\"obius function. For monic irreducible $P$, set $|P|=q^{\deg P}$ and $\Lambda(P^a)=\deg P$ for $a\ge1$, with $\Lambda=0$ elsewhere.

We give an alternate, short proof of twin primes over $\F_q[T]$, previously established in~\cite[Thm.~1.1]{ss}. 
\begin{thm}\label{thm1}
Suppose $q$ is a power of an odd prime $p$ and $q>(600ep)^2$. There is a constant $c=c_q>0$ such that, uniformly for $0\ne h\in\F_q[T]$ with $\deg h<n$,
\[
 \sum_{F\in\M_n}\Lambda(F)\Lambda(F+h) =\Sfr_q(h)q^n+O_q(q^{(1-c)n}),\qquad \Sfr_q(h)=\prod_{P\mid h}\frac{1}{1-|P|^{-1}} \prod_{P\nmid h}\!\left(1-\frac1{(|P|-1)^2}\right).
\]
\end{thm}

Theorem \ref{thm1} recovers the estimate $\Sfr_q(h)q^n/n^2+O_q(q^{(1-c)n}/n^2)$ for irreducible pairs $F,F+h$, with $c>0$ sufficiently small. As in~\cite[Remark~1.2]{ss}, the proof also yields the Goldbach conjecture over $\F_q[T]$ and adapts to more general linear forms in primes. Recently, Gou--Wang--Xu~\cite[Thm.~1.6]{gwx} sharpened the error to $O_q(q^{23n/24})$, building on work of Sawin--Shusterman~\cite{ss} and Das--Howe~\cite{dh}. This article was developed over several discussions with GPT 6.0-6.2 Astra.

The proof of Theorem \ref{thm1} relies only on Deligne's bound~\cite{deligne} and classical inputs of $2$-adic \'etale cohomology, Artin vanishing, and generic affine weak Lefschetz~\cite{katz}. Our short divisor estimate is inspired by the pole argument in the Claude--Alp\"oge proof of Deligne's theorem~\cite[Lemma~2]{alp}. Namely, we compare two trace formulae for a common difference of progression sums. Then the root cover bounds the size of the remaining Frobenius eigenvalues, and the unit group bounds their total multiplicity. For short divisors, this circumvents the need for exterior power bounds of Sawin~\cite[\S8.4]{sawin}.

\begingroup
\setlength{\jot}{1.5pt}
\setlength{\abovedisplayskip}{4pt plus 1pt minus 1pt}
\setlength{\belowdisplayskip}{4pt plus 1pt minus 1pt}
\setlength{\abovedisplayshortskip}{2pt}
\setlength{\belowdisplayshortskip}{3pt}
\enlargethispage{13pt}
\section{Proof of Theorem \ref{thm1}: short and long divisors.}
Let $0\ne h\in\F_q[T]$ with $\deg h<n$. Then we have
\[
 \Lambda(F)=-\sum_{C\mid F}\mu(C)\deg C =-\frac{d}{dz}\prod_{P\mid F}(1-z^{\deg P})\Big|_{z=1}.
\]
For $\Lambda(F)\Lambda(F+h)\neq0$, we have $(F,h)=1$. Writing $F=CB$ and $j=\deg C$, we have
\begin{align}
 S_n(h)&=\sum_{F\in\M_n}\Lambda(F)\Lambda(F+h) =-\sum_{\substack{F\in\M_n\\(F,h)=1}}\sum_{C\mid F} \mu(C)\deg C\,\Lambda(F+h)\notag\\
 &=-\sum_{j=1}^n j\sum_{\substack{C\in\M_j\\(C,h)=1}}\mu(C) \sum_{\substack{B\in\M_{n-j}\\(B,h)=1}}\Lambda(h+CB).
 \label{eq:div}
\end{align}
Set $J=\lfloor 101n/200\rfloor$. For $j\le J$ and $(C,h)=1$, dropping $(B,h)=1$ in \eqref{eq:div} adds only prime powers $h+CB=P^{n/\deg P}$ with $P\mid h$ and $\deg P\mid n$. For fixed $C$, each $P$ determines at most one $B$, so the added weight is at most $\sum_{P\mid h}\deg P<n$.

For $j\le J$, take $C$ with $\mu(C)\ne0$ and $(C,h)=1$. Then $C$ is squarefree and $h\bmod C$ is a unit. Setting $G=h+CB$, so $B=(G-h)/C$, we obtain from Proposition~\ref{prop:short} with $g=C$ and $a=h\bmod C$
\begin{align}
 \sum_{B\in\M_{n-j}}\Lambda(h+CB) =\sum_{\substack{G\in\M_n\\G\equiv h\pmod C}}\Lambda(G) =\frac{q^n}{\varphi(C)}+O_q\!\left(q^{(1-\delta)(n-j)}\right).
\end{align}
Here $\varphi(C)=|(\F_q[T]/C)^\times|$. Since $\#\M_j=q^j$, the progression errors total $\ll_q\sum_{j\le J}j q^j q^{(1-\delta)(n-j)}\le n^2q^{n-\delta(n-J)}$, absorbing the $O_q(n^2q^J)$ from dropping $(B,h)=1$. Proposition~\ref{prop:long} handles $j>J$. Thus
\begin{align}\label{eq:SnC}
S_n(h)+O_q\!\left(n^2q^{n-\delta(n-J)}+n^4q^{(1-c_1)n}\right) = -q^n\sum_{j\le J} j \sum_{\substack{C\in\M_j\\(C,h)=1}}\frac{\mu(C)}{\varphi(C)}.
\end{align}
Consider the power series for $|z|<1$, which by unique factorization gives
\[
A_h(z):=\sum_{\substack{C\ \mathrm{monic}\\(C,h)=1}} \frac{\mu(C)}{\varphi(C)}z^{\deg C} =\prod_{P\nmid h}\left(1-\frac{z^{\deg P}}{|P|-1}\right).
\]
The inner sum in \eqref{eq:SnC} is $[z^j]A_h(z)$. Further
\[
\prod_P\left(1-\frac{z^{\deg P}}{|P|}\right)^{-1} =\sum_{F\ \mathrm{monic}}(z/q)^{\deg F} =\sum_{\nu\ge0}q^\nu(z/q)^\nu =\frac{1}{1-z}.
\]
Hence $A_h(z)=(1-z)H_h(z)$, where
\[
H_h(z):= \prod_{P\mid h}\frac{1}{1-z^{\deg P}/|P|} \prod_{P\nmid h} \frac{1-z^{\deg P}/(|P|-1)}{1-z^{\deg P}/|P|}.
\]
On $|z|\le\sqrt q$, each factor at $P\nmid h$ is $1+O_q(|P|^{-3/2})$, and the factors at $P\mid h$ contribute at most $(1-q^{-1/2})^{-\omega(h)}=q^{o(n)}$. Indeed, for $\deg R\le 2n$ and $R\ne0$, at most $\sum_{a=1}^Kq^a$ primes of degree $\le K$ divide $R$, and at most $2n/(K+1)$ others do. Hence $\omega(R)=o(n)$ uniformly. Cauchy's bound now gives $[z^j]A_h(z)\ll_q q^{-j/2+o(n)}$. Since $\sum_{j=1}^{\infty}j[z^j]A_h(z)=A_h'(1)=-H_h(1)=-\Sfr_q(h)$, we get
\[
\sum_{j\le J} j \sum_{\substack{C\in\M_j\\(C,h)=1}}\frac{\mu(C)}{\varphi(C)} = \sum_{j\le J}j[z^j]A_h(z) = -\Sfr_q(h)+O_q(nq^{-J/2+o(n)}).
\]
Substituting this estimate into \eqref{eq:SnC} and recalling that $J=\lfloor 101n/200\rfloor$, we obtain, uniformly in $h$,
\[
 S_n(h)=\Sfr_q(h)q^n+O_q(q^{(1-c)n}),
\]
choosing $c=c_q$ with $0<c<\min(101/400,49\delta/100,c_1)$. This proves Theorem \ref{thm1} via Propositions \ref{prop:short}, \ref{prop:long}.
\endgroup

\section{Comparing two residue classes}
\begin{prop}[Short divisors]\label{prop:short}
For $q$ as in Theorem~\ref{thm1}, set $\delta=\tfrac12\log_q(\sqrt q/(600ep))>0$. For squarefree $g\in\M_m$ with $1\le m\le J$ and $a\in(\F_q[T]/g)^\times$, we have uniformly
\[
 \sum_{\substack{F\in\M_n\\F\equiv a\pmod g}}\Lambda(F)=\frac{q^n}{\varphi(g)}+O_q\!\left(q^{(1-\delta)(n-m)}\right).
\]
\end{prop}
\begin{proof}
Set $D=n-m$. Let $B_a\simeq\A^D$ parametrize monic $F\equiv a\bmod g$ of degree $n$, and let $X_a$ be its ordered-root cover. For $s\ge1$, an $n$-cycle $\sigma$, and geometric Frobenius, $\Fr$, the twisted trace formula gives
\[
 S_a(s):=\sum_{F\in B_a(\F_{q^s})}\Lambda_{q^s}(F) =\sum_i(-1)^i\tr(\sigma\Fr^s\mid H_c^i(X_a)).
\]
A fixed tuple consists of $x\in\F_{q^{sn}}$ and its successive $q^s$-conjugates. Its polynomial is a power of the minimal polynomial of $x$ over $\F_{q^s}$. Thus $F=P^e$ contributes $\deg P$ tuples and every other $F$ contributes zero.

For units $a,b$, define the interpolation $a(t)=(1-t)a+tb$. Then deleting the finitely many nonunits yields a geometrically connected affine curve $C$ containing $0,1$. The family $f:X\to C$ of ordered-root covers is finite over the coefficient space $\A^D\times C$ of $F=a(t)+gH$, since each root satisfies $F(x_i)=0$.
\smallskip

\noindent\textit{The boundary.}
Let $\alpha_j$ be the geometric roots of $g$. As in Sawin~\cite[\S3]{sawin}, the compactification $\bar f:\bar X\to C$ in $(\PP^1)^n\times C$ has equations, for each $1\le j\le m$,
\[
 \prod_i(\alpha_j z_i-x_i)=a(t)(\alpha_j)\prod_i z_i.
\]
Write the open immersion $u:X\hookrightarrow\bar X$ and closed immersion of its boundary $z:Z\hookrightarrow\bar X$. Stratify $Z$ by the exact index sets $I_\infty,I_j$ where coordinates equal $\infty,\alpha_j$, respectively. All these sets are nonempty by the boundary equations. On the chart of a stratum $Z_0\times C$, set $v_i=1/x_i$ for $i\in I_\infty$ and $y_i=\alpha_j-x_i$ for $i\in I_j$. Then
\[
 \prod_{i\in I_j}y_i=e_j\prod_{i\in I_\infty}v_i,\qquad e_j=\frac{a(t)(\alpha_j)} {\prod_{i\in I_\infty}(\alpha_jv_i-1) \prod_{i\notin I_j\cup I_\infty}(\alpha_j-x_i)} .
\]
Each $e_j$ is a unit near the stratum. Divide one $y_i$ in each $I_j$ by $e_j$, keeping all other coordinates fixed. This map fixes the stratum and has Jacobian determinant $\prod_j e_j^{-1}$ there, since the selected $y_i$ vanish. Thus it is \'etale near the stratum, and pulls back the model with all $e_j=1$ and open part $\prod v_i\ne0$. The model pair is a product over $C$, so \'etale and smooth base change identify $(z^*Ru_*\K)|_{Z_0\times C}$ with a pullback from $Z_0$. Its compactly supported pushforward to $C$ is geometrically constant by K\"unneth's formula. By successively removing open strata, the localization triangles give the cohomology sheaves of $K=R(\bar f z)_*z^*Ru_*\K$ filtrations with geometrically constant quotients, so they are lisse.

\smallskip\noindent\textit{The affine part.}
For affine \'etale $V\to C_{\overline{\F}_q}$, $X_V$ is affine of dimension at most $D+1$. Artin vanishing gives $R^if_*\K=0$ for $i>D+1$. Generic base change and affine vanishing on the $D$-dimensional generic fiber make $R^{D+1}f_*\K$ punctual, so its map to the lisse $\mathcal H^{D+1}(K)$ is zero. The triangle $Rf_!\K\to Rf_*\K\to K\to$ gives $R^if_!\K\simeq\mathcal H^{i-1}(K)$ for $i>D+1$. Both $\Fr$ and $\sigma$ preserve the filtration by successive geometric monodromy invariants. $\Fr$ at $0$ and $1$ acts identically on its quotients, so the traces of $\sigma\Fr^s$ agree for $i>D+1$. Fix an embedding $\overline{\Q_2}\hookrightarrow\mathbb C$ for all eigenvalue bounds. For $s\ge1$ and $i\le D+1$, Deligne's weight bound~\cite{deligne} gives
\begin{equation}\label{rate}
 |S_a(s)-S_b(s)|\le C_{n,g,a,b}\,q^{s(D+1)/2}.
\end{equation}
Indeed $\sigma$ has finite order and commutes with $\Fr$. One may take $C_{n,g,a,b}$ to be the sum of the dimensions in degrees $i\le D+1$ for the two fibers.

For the universal polynomial $F$ over $B_a$, let $\pi:G_a\to B_a$ be the group of units of $\mathcal O_{B_a}[T]/(F)$. It is open in a rank-$n$ vector bundle. If $F$ has $r$ distinct geometric roots, its geometric fiber is $(\mathbb{G}_m)^r\times\A^{n-r}$, since a unit in each truncated polynomial ring has nonzero constant coefficient. $\Fr$ permutes the torus factors with the roots. For $0\le j\le n$, set $\mathcal E_j=R^{2n-j}\pi_!\K(n-j)$. Then the stalk of $\mathcal E_j$ at $F$ is the $j$th exterior power of the permutation representation on the distinct roots of $F$. Indeed, this follows from compactly supported base change, Poincar\'e duality and the K\"unneth formula, since $H^1(\mathbb G_m)=\K(-1)$. Thus for $F\in B_a(\F_{q^s})$ and irreducible $P\mid F$ over $\F_{q^s}$, we have the trace
\[
 \sum_{j\le n} (-z)^j\tr(\Fr^s\mid(\mathcal E_j)_F)
 =\prod_{P\mid F}(1-z^{\deg P}).
\]
Its derivative at $z=1$ is $-\Lambda_{q^s}(F)$. Summing over $F\in B_a(\F_{q^s})$ and applying the trace formula gives
\[
 S_a(s)=\sum\nolimits_{j\le n}\sum\nolimits_u(-1)^{u+j+1}j\,\tr\bigl(\Fr^s\mid H_c^u(B_a,\mathcal E_j)\bigr).
\]

\smallskip\noindent\textit{Total multiplicity.}
For $L>1$ coprime to $q$, the power map $[L]:u\mapsto u^L$ is \'etale since its differential is multiplication by the unit $Lu^{L-1}$. Applying $R\pi_!$ to the \'etale trace $R[L]_!\K\to\K$ gives an endomorphism of $R\pi_!\K$, since $\pi\circ[L]=\pi$. On each geometric fiber the trace on $H_c^v$ is dual to pullback on $H^{2n-v}$, up to Tate twist. Pullback multiplies torus $H^1$ by $L$, hence its $(2n-v)$th exterior power by $L^{2n-v}$. Thus $[L]$ acts on $E_2^{u,v}=H_c^u(B_a,R^v\pi_!\K)$ by $L^{2n-v}$. For $\nu\ge2$, $d_\nu$ changes the row from $v$ to $v-\nu+1$ and commutes with $[L]$, so it vanishes. Taking dimensions at $E_\infty=E_2$ gives $\sum_j b_c(B_a,\mathcal E_j)=b_c(G_a)$, where $b_c$ denotes the sum of Betti numbers with compact support.

By B\'ezout, a unit $P\bmod F$ with $\deg P<n$, has unique $Q,W$ of degree $<n$ with $PQ-FW=1$. Comparing coefficients through degree $2n-1$ presents $G_a$ by $r=2n$ quadrics in $N=D+3n$ variables. The inverse $Q$ depends regularly on $(F,P)$ by the adjugate formula, so the solution scheme is the open subset of $B_a\times\A^n$ where $P$ is invertible modulo $F$, smooth of dimension $D+n=N-r$. Applying Lemma~\ref{lem:betti} with $r=2n$ and $N=D+3n$ gives
\[
 b_c(G_a)\le 2^{2n}\binom{D+3n+1}{2n+1}\le 2^{D+5n+1}.
\]

\smallskip\noindent\textit{The pole argument.}
Grouping equal eigenvalues gives $S_a(s)-S_b(s)=\sum_\alpha c_\alpha\alpha^s$ with $\sum|c_\alpha|\le n(b_c(G_a)+b_c(G_b))\le n2^{D+5n+2}$. By \eqref{rate} the generating series is holomorphic for $|z|<q^{-(D+1)/2}$. Its rational expression $\sum_\alpha c_\alpha\alpha z/(1-\alpha z)$ has a pole at $1/\alpha$ whenever $c_\alpha\ne0$, so $|\alpha|\le q^{(D+1)/2}$. At $s=1$ this gives $|S_a(1)-S_b(1)|\le n2^{D+5n+2}q^{(D+1)/2}$. The logarithmic derivative of the Euler product gives $\sum_{F\in\M_n}\Lambda(F)=q^n$. Removing powers of primes dividing $g$ gives the average
\[
 \frac1{\varphi(g)}\sideset{}{^*}\sum_b S_b(1) =\frac{q^n-E_g(n)}{\varphi(g)},\qquad E_g(n)=\sum_{\deg P\mid n}(\deg P){\bf 1}_{P \mid g} \le m.
\]
Since $D\ge n-J\ge49n/100$ and $2^{1+500/49}<1800e\le600ep<\sqrt q$, averaging over $b$ and absorbing $n$ gives
\[
 \left|S_a(1)-\frac{q^n}{\varphi(g)}\right| \ll n\,2^{5n+D}q^{(D+1)/2}+\frac{m}{\varphi(g)} \ll_q q^{(1-\delta)D}.\qedhere
\]
\end{proof}

\section{Quadrics and hyperplane complements}
\begingroup
\setlength{\topsep}{3pt plus 1pt minus 1pt}
\setlength{\abovedisplayskip}{3pt plus 1pt minus 1pt}
\setlength{\belowdisplayskip}{3pt plus 1pt minus 1pt}
\begin{lemma}[Cohomology of hyperplane complements]\label{lem:hyperplanes}
Let $U$ be the complement of at most $s$ affine hyperplanes over an algebraically closed field of odd characteristic. Products of $i$ Kummer classes $[h]\in H^1(U,\F_2)$ of their defining equations span $H^i(U,\F_2)$, and $\dim H^i(U,\F_2)\le\binom{s}{i}$.
\end{lemma}
\begin{proof}
Induct on $s$, starting with affine space. Delete $H=\{h=0\}$ from the arrangement and let $U'$ be the resulting complement. Then $Z=U'\cap H$ is $H$ minus at most $s-1$ hyperplanes. By localization,
\[
 H^i(U',\F_2)\longrightarrow H^i(U,\F_2) \xrightarrow{\partial}H^{i-1}(Z,\F_2)(-1).
\]
The bound follows by Pascal's identity. Each Kummer generator on $Z$ lifts from $U'$. For a product $v$ of such lifts, $\partial([h]\smile v)=v|_Z$ because $h$ has a simple zero on $Z$. This proves generation.
\end{proof}

\begin{lemma}[Betti bound for intersections of quadrics]\label{lem:betti}
Let $V\subset\A^N$ be smooth of pure dimension $d=N-r$, cut out scheme-theoretically by $r$ equations of degree at most two over an algebraically closed field of odd characteristic. Then
\[
 b_c(V):=\sum_i\dim H_c^i(V,\K)\le 2^r\binom{N+1}{r+1}.
\]
\end{lemma}
\begin{proof}
Take a general flag of smooth affine sections $V=V_d\supset\cdots\supset V_0$, $V_j\subset\A^{r+j}$ of dimension $j$. Weak Lefschetz~\cite[Cor.~A.5]{katz} for $\K[j]$ on $V_j$ makes $H^k(V_j)\to H^k(V_{j-1})$ an isomorphism for $k<j-1$ and injective for $k=j-1$. Thus $H^k(V)\hookrightarrow H^k(V_k)$ for $k\le d$. Artin vanishing gives $H^k(V)=0$ for $k>d$. By duality it suffices to bound $\dim H_c^k(V_k)$ by $2^r\binom{r+k}{k}$, since $\sum_{k=0}^d\binom{r+k}{k}=\binom{N+1}{r+1}$.

Set $m=r+k$. Join the degree-two homogenizations of the equations of $V_k$ at $t=0$ to diagonal quadrics $\sum_{i=0}^m a_{ji}x_i^2=0$ at $t=1$, choosing every $r$ columns of $(a_{ji})$ independent. Every diagonal solution in $\PP^m$ has at least $r+1$ nonzero coordinates, so the Jacobian has rank $r$, also on the boundary $x_0=0$ when nonempty. The projective rank-drop loci of the pencil and its boundary have closed images missing $1$. Smooth proper base change and localization thus identify the Betti numbers with compact support of the diagonal and geometric generic affine fibers.

For the column $G$ of defining quadrics, Euler's identity gives $\partial_0G=-\sum_{i=1}^m x_i\partial_iG$ at a common zero in $x_0=1$. Thus affine rank drops lie over finitely many parameters. Delete just these, retaining the smooth affine fibers at $0,1$. The resulting family $\pi:\mathcal V\to B$ has smooth affine fibers and total space of dimensions $k$ and $k+1$. Artin vanishing and duality give $R^i\pi_!\K=0$ for $i<k$ and $H_c^k(\mathcal V)=0$. For $\mathcal H=R^k\pi_!\K$, compactly supported Leray gives $H_c^0(B,\mathcal H)=H_c^k(\mathcal V)=0$. For a dense open immersion $j:U\hookrightarrow B$ with $\mathcal H|_U$ lisse, the kernel of $\mathcal H\to j_*j^*\mathcal H$ has finite support, and its sections inject into $H_c^0(B,\mathcal H)=0$. Thus $\mathcal H_0$ embeds in the inertia invariants $(\mathcal H_{\bar\eta})^{I_0}$ at $0$, reducing us to the diagonal fiber.

There $y_i=x_i^2$ ($1\le i\le m$, $x_0=1$) gives a finite map to an affine $k$-plane $L$. On each line the pushforward under squaring splits as the constant sheaf and the quadratic Kummer sheaf extended by zero. Taking products and restricting to $L$ by proper base change gives the summands $H_c^k(U_S,\mathcal L_S)$ for $S\subseteq\{1,\ldots,m\}$, with $U_S=L\setminus\bigcup_{i\in S}\{y_i=0\}$ and $\mathcal L_S$ the tensor product of the Kummer sheaves for $i\in S$. By duality each summand has dimension at most $\dim H^k(U_S,\F_2)$, since the rank-one $\Z_2$-local system $\mathcal L_{S,\Z_2}$ reduces to $\F_2$ and integral cohomology modulo two injects into mod-two cohomology.
By Lemma~\ref{lem:hyperplanes}, $\dim H^k(U_S,\F_2)\le\binom{|S|}{k}$. Summing over $S$ counts pairs $J\subseteq S$ with $|J|=k$. Thus
\[
 \dim H_c^k(V_k)\le \sum_{S\subseteq\{1,\ldots,m\}}\binom{|S|}{k} =2^{m-k}\binom{m}{k}=2^r\binom{r+k}{k}.\qedhere
\]
\end{proof}
\endgroup
{\it Remark:} Wan--Zhang~\cite[Thm.~4.2.1]{wan} give bounds for the individual Betti numbers of affine complete intersections of arbitrary degrees.

\section{Long divisors and quadratic characters}
\begin{prop}[Long divisors]\label{prop:long}
Under the hypotheses of Theorem~\ref{thm1}, the terms with $j>J$ in \eqref{eq:div} contribute $O_q(n^4q^{(1-c_1)n})$ uniformly in $h$, for some $c_1=c_1(q)>0$.
\end{prop}
\begin{proof}
Fix $j>J$ and expand $\Lambda(N)$ for $N=BC+h$. For each divisor $L\mid N$ write $N=QZ$. Take $Q=L$ if $\deg L\le n/2$ and $Z=L$ otherwise, so $k=\deg Q\le n/2$, strictly in the second case. Since $(BC,h)=1$, we have $(N,h)=(B,N)=1$ and hence $(BQ,h)=(B,Q)=1$. Choose $u\equiv-h/B\bmod Q$ of degree $<k$ ($u=0$ if $Q=1$). All solutions of $BC+h=QZ$ are given uniquely by
\begin{equation}\label{eq:forms}
 C=u+QW,\qquad Z=v_0+BW,\qquad v_0=(h+Bu)/Q,\qquad W\in\M_d,\quad d=j-k>n/200 .
\end{equation}
The two cases give weights $jk\,\mu(Q)$ and $j(n-k)$ times the respective sums
\[
 \sum_{\substack{W\in\M_d\\(C,h)=1}}\mu(C),\qquad \sum_{\substack{W\in\M_d\\(C,h)=1}}\mu(C)\mu(Z).
\]
There are at most $q^{n-j+k}=q^{n-d}$ pairs $B,Q$, and the degree weights and sums over $j,k$ cost at most $2n^4$. It suffices to bound each $W$-sum by $O_q(q^{d-c_1n})$. Write $f_1=C$, $f_2=Z$ when present, and $f_i=a_i+A_iW$. Reducing $Qv_0-Bu=h$ modulo $Q$ and $B$ gives $(u,Q)=(v_0,B)=1$, so $(a_i,A_i)=(f_i,A_i)=1$.

Choose one monic representative $r$ for each derivative $W'$. Since the kernel of differentiation consists of $p$th powers, $W=r+s^p$, $\deg s<t=\lceil d/p\rceil$, gives $q^{d-t}$ fibers of size $q^t$. On each, suppress the index $i$ and set
\[
 D=Af'-A'f=A^2r'+Aa'-A'a .
\]
If $D=0$, coprimality forces $f\mid f'$, hence $f'=0$ and $\mu(f)=0$. Otherwise write $D=\lambda\prod P^e$, $m=\deg f$, and let $b_P$ be $A\bmod P$ if $P\nmid A$ and $a\bmod P$ otherwise. Writing $\eta_P$ for the residue-field quadratic character extended by zero,
\begin{align*}
 \mu(f)&=\varepsilon\!\prod_{P^e\Vert D,\,P\nmid A}\eta_P(s+c_P)^e, & c_P^p&=r+a/A\pmod P,\\
 \varepsilon&=(-1)^m\eta_q\!\left(\frac{(-1)^{\binom m2+m\deg D}\lambda^m} {\operatorname{Res}(a+Ar,A)}\right)\prod_{P^e\Vert D}\eta_P(b_P)^e .
\end{align*}
Indeed Frobenius acts on the Vandermonde by the sign of the root permutation, giving Pellet's formula $\mu(f)=(-1)^m\eta_q(\operatorname{disc}f)$, also for repeated roots. For monic $f$, $\operatorname{disc}f=(-1)^{\binom m2}\operatorname{Res}(f,D)/\operatorname{Res}(f,A)$. The denominator equals $\operatorname{Res}(a+Ar,A)$ since $f\equiv a+Ar\bmod A$ and both have degree $m$. Reversing $\operatorname{Res}(f,D)$ gives the stated factors by the norm formula, since $f\equiv A(s+c_P)^p\bmod P$ for $P\nmid A$ and $f\equiv a\bmod P$ otherwise.

For finitely many primes $P$, set $k_P=\F_q[T]/P$ and choose punctures $C_P\subset k_P$. Let $u_P$ vanish on $C_P$ and elsewhere be a product of characters $\eta_P(x-a)$ over a subset of $a\in C_P$. The empty product is $1$. Set $u_P=1$ at other primes, $M=\sum_P|C_P|\deg P$ and $\langle u_P\rangle=|P|^{-1}\sum_{x\in k_P}u_P(x)$. Sawin--Shusterman~\cite[Thm.~1.3]{shorttrace} give a conductor bound for short trace sums. Here the main term retains the local averages, including those at primes where $u_P$ is the indicator function of $k_P\setminus C_P$.
\begin{lemma}[Comparison of short and complete sums]\label{lem:comparison}
For $t\ge1$,
\begin{equation}\label{eq:comp}
 \left|q^{-t}\sum_{\deg v<t}\prod_P u_P(v\bmod P) -\prod_P\langle u_P\rangle\right| \le 2\sum_{i\ge t-1}\binom Mi q^{-i/2}.
\end{equation}
The error is $O_{q,R}(q^{-\epsilon t})$ if $M/t\le R<\sqrt q/e$, for some $\epsilon=\epsilon(q,R)>0$.
\end{lemma}
\begin{proof}
Over $\overline{\F}_q$, let $X$ be the product of the punctured lines indexed by the roots $\alpha$ of the primes with $C_P\ne\varnothing$, with conjugate punctures. Evaluation $v\mapsto(v(\alpha))_\alpha$ maps the open $U\subset\A^t$ avoiding these punctures to $X$. Both descend to $\F_q$. The square root of the product of the linear factors in the characters gives a quadratic Kummer local system $\Lcal$ on $X$ with the required traces, since $\eta_P=\eta_q\circ N_{k_P/\F_q}$. For $t\ge\dim X$ the means agree by the Chinese remainder theorem. Assume $t<\dim X$.

By K\"unneth, products of Kummer classes from $i$ distinct evaluation points give a basis of $H^i(X,\F_2)$. Their restrictions span $H^i(U,\F_2)$ by Lemma~\ref{lem:hyperplanes}, since two classes from the same factor have zero product by pullback from a punctured line. For $i<t$, interpolation makes any $i$ hyperplanes $v(\alpha)=a$ with distinct $\alpha$ meet transversely in an affine subspace of dimension $t-i$. A further hyperplane is parallel to a chosen one or gives an independent evaluation, since $i+1\le t$. Thus none contains this subspace. At a point on no further hyperplane, the iterated residue is $1$ on the chosen product and $0$ on the others. Thus restriction is an isomorphism for $i<t$. Both Betti numbers in degree $i$ are at most $\binom Mi$.

Write $H^j(X,U;-)$ for the cohomology of the cone of restriction shifted by $-1$. The preceding isomorphisms give $H^j(X,U;\F_2)=0$ for $j<t$. The rank-one $\Z_2$-local system $\Lcal_{\Z_2}$ reduces to $\F_2$, so the multiplication-by-two sequence injects $H^j(X,U;\Lcal_{\Z_2})/2$ into this zero group. Finiteness and Nakayama give integral vanishing for $j<t$, hence restriction with coefficients in $\Lcal$ is an isomorphism for $i<t-1$. In both cases the same sequence bounds twisted Betti numbers by mod-two ones (cf.~\cite[Prop.~7.1]{gwx}).

On either smooth $b$-dimensional space, the trace formula and duality give the sum of the trace function divided by $q^b$ as $\sum_i(-1)^i\tr(\Fr^{-1}\mid H^i(\Lcal^\vee))$. These traces agree for $i<t-1$ by Frobenius-equivariance. The weights on $H_c^{2b-i}$ bound each remaining inverse eigenvalue by $q^{-i/2}$, giving \eqref{eq:comp}. If $M/t\le R<\sqrt q/e$, then $z=t/M>q^{-1/2}$ and the tail without the factor $2$ is at most $(q^{-1/2}/z)^{t-1}(1+z)^M\le\sqrt q\,(eM/(t\sqrt q))^t$.
\end{proof}

\section{Averaging over derivatives}
For even $e$ the factor $\eta_P(s+c_P)^e=1$ on nonzero inputs. Since $(Q,h)=1$, the condition $(C,h)=1$ excludes one residue of $s$ at each $P\mid h$. When both character factors occur at $P$, $P\nmid BQ$ and $c_{2,P}^p-c_{1,P}^p=h/(BQ)\bmod P$. Their zeros are distinct for $P\nmid h$, and at a shared zero the exponents add and the point stays excluded. Since $\deg a_i<d+\deg A_i$, we have $\deg D_i\le d+2\deg A_i$. The character factors contribute at most $2(d+\deg Q+\deg B)=2n$ punctures, the shift at most $\deg\rad h<n$, so $M<3n$. Thus $M/t<600p$ by $d>n/200$, and $R=600p$ is admissible since $\sqrt q>600ep$.

Set $A=\prod_{P\nmid Qh,\ v_P(D_1)\text{ odd}}P$. For each $P\mid A$ the complete local sum has absolute value at most one. A single quadratic character sums to zero. Deleting a second point changes its sum by at most one. For $a\ne b$ the change $y=(x-a)/(x-b)$ gives $\sum_{x\in k_P}\eta_P((x-a)(x-b))=-1$. Hence $|\langle u_P\rangle|\le |P|^{-1}$ at $P\mid A$ and $|\langle u_P\rangle|\le1$ elsewhere. By Lemma~\ref{lem:comparison}, the normalized fiber sum is bounded in absolute value by $q^{-\deg A}+O_q(q^{-\epsilon t})$, where $\epsilon=\log_q(\sqrt q/(600ep))=2\delta$. Next fix a monic $A$. Write $D_1=\lambda A GY^2$ with $G\mid\rad(Qh)$ squarefree, $Y$ monic and $\lambda\in\F_q^\times$. There are at most $(q-1)2^{\omega(Qh)}=q^{o(n)}$ choices for $\lambda,G$ by Section~1. For each choice,
\[
 \lambda A G Y^2\equiv Qu'-Q'u\pmod{Q^2},\qquad \deg Y\le\deg Q+d/2.
\]
Fix one solution $Y_0$. For $P^b\Vert Q$, squarefreeness of $AG$ gives $P^{2b-1}\mid (Y-Y_0)(Y+Y_0)$. One factor has valuation at least $b$, so $Y\equiv\pm Y_0\pmod{P^b}$. There are at most $2^{\omega(Q)}$ classes modulo $Q$ and hence $q^{d/2+o(n)}$ possibilities for $Y$. Each $D_1$ determines $r'$. Summing over the fibers on which all $D_i$ are nonzero gives
\[
 \sum_{r'} q^{-\deg A(r')}\le \sum_{\nu\le 2n} q^\nu q^{-\nu}q^{d/2+o(n)}=q^{d/2+o(n)}.
\]
Undoing the normalization costs $q^t$ per fiber. Summing the error term in \eqref{eq:comp} over the $q^{d-t}$ fibers, we bound the $W$-sum by
\[
 q^{d/2+t+o(n)}+O_q(q^{d-\epsilon t}).
\]
Since $d/p\le t\le d/3+1$ and $d>n/200$, choosing $c_1=c_1(q)$ with $0<c_1\le\min(1/3200,\epsilon/(200p))$ gives $O_q(q^{d-c_1n})$. Summing over the $q^{n-d}$ possible pairs with the degree weights proves Proposition~\ref{prop:long}.
\end{proof}

This completes the proof of Theorem~\ref{thm1}. Since $F\mapsto F+h$ permutes $\M_n$ and $\sum_{\deg P=a}\deg P\le q^a$, proper prime powers in either position contribute $\ll n\sum_{a\le n/2}q^a\ll_q nq^{n/2}$. Each remaining pair has weight $n^2$. Finally $\mathfrak S_q(h)\ge\mathfrak S_q(1)>0$, so the formula is a uniform asymptotic.


\begingroup\footnotesize
\begin{thebibliography}{9}\setlength{\itemsep}{1pt}
\bibitem{ss} W. Sawin, M. Shusterman, \href{https://arxiv.org/abs/1808.04001}{On the Chowla and twin primes conjectures over $\F_q[T]$}, \emph{Ann. of Math.} \textbf{196} (2022), 457--506.
\bibitem{sawin} W. Sawin, \href{https://arxiv.org/abs/2102.09730}{Square-root cancellation for sums of factorization functions over squarefree progressions in $\F_q[t]$}, \emph{Acta Math.} \textbf{233} (2024), 285--418.
\bibitem{katz} N. M. Katz, \href{https://web.math.princeton.edu/~nmk/old/ACT.pdf}{Affine cohomological transforms, perversity, and monodromy}, \emph{J. Amer. Math. Soc.} \textbf{6} (1993), 149--222, Appendix A.
\bibitem{deligne} P. Deligne, \href{https://numdam.org/articles/10.1007/BF02684780/}{La conjecture de Weil. II}, \emph{Publ. Math. IH\'ES} \textbf{52} (1980), 137--252, Thm.~3.3.1.
\bibitem{alp} \href{https://hexagonmath.org/pdf/2611.00789v1\#page=4}{A short proof of Deligne's bound for Frobenius eigenvalues, after Alp\"oge}, Hexagon (2026).
\bibitem{gwx} H. Gou, V. Y. Wang and M. W. Xu, \href{https://arxiv.org/abs/2611.18825}{Landau's problems through ratios of $L$-functions}, arXiv (2026).
\bibitem{wan} D. Wan, D. Zhang, \href{https://arxiv.org/abs/2501.12623}{Betti number bounds for varieties and exponential sums}, \emph{Adv. Math.} \textbf{490} (2026), 110852.
\bibitem{shorttrace} W. Sawin, M. Shusterman, \href{https://arxiv.org/abs/2512.24080}{Short sums of trace functions over function fields and their applications}, arXiv (2025).
\bibitem{dh} R. Das, S. Howe, \href{https://arxiv.org/abs/2204.04165}{Cohomological and motivic inclusion-exclusion}, \emph{Compos. Math.} \textbf{160} (2024), 2228--2283.
\end{thebibliography}\endgroup
\end{document}